\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\author{requirebuzz}
\date{}

\title{Exact Ekeland--Hofer--Zehnder Capacities of Planar Suspensions and Berezovik's Question 3.10}
\begin{document}\maketitle
\begin{abstract}
We compute the Ekeland--Hofer--Zehnder capacity of a suspension with an arbitrary centrally symmetric planar section and centrally symmetric base. The formula answers Berezovik's Question 3.10 in the negative and includes the disk formula and finite saturation for certain sections.\end{abstract}
\section*{Statement and proof}

Let $P$ be an origin-symmetric planar convex body. Use symplectic coordinates $(u,v)$ with $v=\omega(e,x)$ and $\max_P |v|=1$. For an origin-symmetric convex body $X$ in a symplectic vector space set
\[
 S_P(X)=\{(x,y): x\in P,\ |v(x)|+\|y\|_X\le1\},\qquad c=c_{\rm EHZ}(X).
\]
Let $w(h)$ be the width of the slice $v=h$, put $A(h)=2\int_0^h w(s)\,ds$, and set $C_{\rm top}=\lim_{h\uparrow1}w(h)/(1-h)$. The capacity is $c$ if $c\le w(0)$; it is $A(h)+(1-h)w(h)$ if $w(0)<c<C_{\rm top}$, with any $h$ satisfying $c=w(h)/(1-h)$; and it is $A(1)$ if $C_{\rm top}<\infty$ and $c\ge C_{\rm top}$. Overlapping endpoint formulas agree.
\par\smallskip
By Haim--Kislev's formula in Berezovik's signed normalization (Theorem 3.7), reciprocal capacity is the supremum of $\sum_{i<j}\gamma_i\gamma_j\omega(z_i,z_j)$ for finite ordered lists of polar points and nonnegative total mass one. To see that the polytope formula admits arbitrary polar points, use linearity in each slot to replace points by vertices, and concentrate weights on just one slot of a repeated or antipodal pair: the mutual score is zero and all other terms depend affinely on the split. Symmetric polytopal approximation then works by monotonicity and degree-two homogeneity.
\[
 S_P(X)^\omega=\operatorname{conv}\big((P^\omega\times0)\cup(\{\pm e\}\times X^\omega)\big).
\]
Indeed polarizing the right side gives precisely the two defining inequalities. By linearity use generators of this convex hull. Lifted entries have zero mutual planar score, and their base score depends only on projected order. Thus place all lifted entries in that order at one maximizing planar slot with one sign. Move the planar prefix before that block to the end, negating its entries: crossing pairs reverse both sign and order, so all scores are unchanged. Negate all planar coordinates if needed, leaving sign $+e$ for the first block.
Write $(U,V)$ for the normalized ordered planar score of a list in $P^\omega$ and its mean pairing with $e$ in the first argument. The closure of these pairs is compact; set $G(k)=\max(U+kV)$ over that closure. With lifted mass $a$, the base score supremum is $a^2/c$. Putting $k=a/(1-a)$ and $s=1/c$, the total supremum is
\[
 \max_{0\le k\le\infty} \frac{sk^2+G(k)}{(1+k)^2},
\]
with endpoint $s$ at infinity.
\par\smallskip
For $t>1$ the planar polar of $\operatorname{conv}(P^\omega,\pm te)$ equals $P\cap\{|v|\le 1/t\}$. Since planar capacity is area, its reciprocal is $F(t)=1/A(h)$, $h=1/t$. The same block argument expresses it as the maximum of $(1-a)^2U+ta(1-a)V$. Its maximizing masses are interior since $F(t)>1/A(1)$. Stationarity gives $F=t(1-a)V/2$, and differentiability gives $F'=a(1-a)V$ by comparing the supporting affine function of $t$ at an optimizer. Hence
\[
 a=\frac{hw(h)}{A(h)},\qquad k=\frac{ta}{1-a}=\frac{w(h)}{A(h)-hw(h)},\qquad
 V=\frac{2h}{A(h)-hw(h)}.
\]
Here $k$ is the argument of $G$. Width is concave, even, nonincreasing for $h\ge0$, and positive for $h<1$. The denominator $A(h)-hw(h)$ is strictly increasing: its increment from $x$ to $y<1$ is at least $(y-x)w(y)$. Thus $k$ bijects $(0,1)$ onto $(k_0,\infty)$ in reverse order, with $k_0=w(1)/(A(1)-w(1))$. All maximizing pairs at such $k$ give the same $V$ because each is an optimizer of the auxiliary problem with the same $a$ and $F$ is differentiable. Consequently $G'=V$ and $G=(t+k)V/2$.
\par\smallskip
If $k_0>0$, take a limiting auxiliary optimizer as $t\downarrow1$. Its mass is $a_*=w(1)/A(1)$. Because $e\in P^\omega$, any amount of the initial mass at $e$ may be treated as the first entry of the planar list while preserving the whole score. In the closure this is justified by the continuous formulas $U'=(b^2U+\delta bV)/(b+\delta)^2$, $V'=bV/(b+\delta)$, where $b=1-a_*$ and $\delta$ is relabeled mass. At $t=1$ the maximum planar score remains $1/A(1)$ for each mass between $0$ and $a_*$. Thus the true objective on $[0,k_0]$ is $1/A(1)+s[k/(1+k)]^2$, nondecreasing. If $k_0=0$ this interval is one point.
\par\smallskip
On $k>k_0$ the derivative has sign
\[
 2sk+(1+k)V-2G=2k\big(s-(1-h)/w(h)\big).
\]
Concavity and $w(1)\ge0$ make $w(h)/(1-h)$ nondecreasing. Thus the objective attains its maximum at the stated endpoints or at an interior value of the ratio. At an interior stationary point the value is $tV/[2(1+k)]$, with reciprocal $A(h)+(1-h)w(h)$. Finite $C_{\rm top}$ implies $w(1)=0$. If $C_{\rm top}=w(0)$, then $w(h)=w(0)(1-h)$ and the endpoint formulas agree. This also handles any flat interval of ratios by continuity.
\par\smallskip
For Berezovik's hexagon with $e=(1,1)$ and coordinates $(x,y-x)$, $w(h)=2-h$. The answer is $c$ for $c\le2$ and $3-1/(c-1)$ for $c\ge2$; symplectically self-polar polytopes have $c>2$ by Berezovik's inequality (1.2), so his bound is attained. For the unit disk $w(h)=2\sqrt{1-h^2}$, giving $c$ for $c\le2$ and $\pi-4\arctan(2/c)+8c/(c^2+4)$ for $c>2$. For $P=\{(u,v):|v|\le1,\ |u|\le 1-v^2\}$, the threshold is $4$ and the constant saturated capacity is $8/3$.
\par\medskip Mark Berezovik, \emph{Symplectically self-polar polytopes of minimal capacity}, arXiv:2310.14998v2, Definition 2.1, Theorems 2.7 and 3.7, and Question 3.10.
\par\medskip\noindent AI tools used: ChatGPT.
\end{document}